\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,textwidth=152mm,hcentering,top=26mm,bottom=28mm,headsep=6mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{\begingroup\footnotesize\fontencoding{OT1}\selectfont\endgroup}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Isometric embeddings of Hilbert balls into Banach spaces},
 pdfauthor={Samir Hamad},
 pdfsubject={Isometrically representing subsets and two questions of Dutrieux and Lancien}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\K}{\mathbb K}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathcal F}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\dist}{dist}

\title[Isometric embeddings of Hilbert balls]
{Isometric embeddings of Hilbert balls into Banach spaces}

\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{15 December 2026}


\begin{document}

\begin{abstract}
Let $H$ be a separable real or complex Hilbert space of dimension
at least two. We construct a separable Banach space $Z$ which
contains an isometric copy of the closed unit ball of $H$ and
has no two-dimensional subspace with a smooth norm. Thus every
bounded subset of $H$ embeds isometrically into $Z$, although
$Z$ contains no linear isometric copy of $H$. Taking $H$ to be
the Euclidean plane answers two questions of Dutrieux and Lancien.
\end{abstract}
\maketitle

\section{Introduction}

We denote the closed unit ball of a Banach space $X$ by $B_X$.
An isometric embedding need not be linear. We first recall some
results for real Banach spaces.

Let $f:X\to Y$ be an isometric embedding with $f(0)=0$.
Figiel \cite{fig} proved that there is a linear contraction
$Q:\overline{\operatorname{span}}\,f(X)\to X$ such that
$Qf(x)=x$ for every $x\in X$. Godefroy and Kalton
\cite[Corollary~3.3]{gk} proved that if $X$ is separable, then
$Y$ contains a linear isometric copy of $X$.

Following Dutrieux and Lancien \cite{dl}, we say that a subset
$K$ of a separable Banach space $X$ \emph{isometrically represents}
$X$ if every Banach space containing an isometric copy of $K$
contains a linear isometric copy of $X$. They proved that $B_X$
isometrically represents $X$ when $X$ is finite-dimensional and
polyhedral or $X=c_0$. They also found compact isometrically
representing subsets of $\ell_1$ and of $C(M)$ for every compact
metric space $M$. See \cite[Theorem~3.1 and Section~4]{dl}.

Dutrieux and Lancien asked whether $B_X$ always isometrically
represents $X$ and whether every separable Banach space admits a
compact isometrically representing subset \cite[p.~500]{dl}.
In connection with the first question, Melleray
\cite[pp.~84--85]{mel} considered distance functions on the ball
and suggested the Euclidean plane as a possible counterexample.
Zhou, Zhang and Liu \cite[Theorems~2.8 and~3.4]{zzl} proved that
an isometric embedding of $B_X$ into $Y$ implies the existence of
an isometric embedding of $X$ into $Y^{**}$, and of a linear
isometric embedding of $X$ into $Y$ if $Y$ is weakly nearly
strictly convex.

Both questions of Dutrieux and Lancien have negative answers.
Let $\K=\R$ or $\C$. Dimensions and linear maps are taken over
$\K$. A norm is called smooth if it is G\^ateaux differentiable
at every nonzero point. In the complex case we take derivatives
on the underlying real space.

\begin{theorem}\label{thm:main}
Let $H$ be a separable Hilbert space over $\K$ with $\dim H\ge2$.
There are a separable Banach space $Z$ over $\K$ and an isometric
embedding $j:B_H\to Z$ with $j(0)=0$ such that no two-dimensional
subspace of $Z$ has a smooth norm.
\end{theorem}

\begin{corollary}\label{cor:bounded}
No bounded subset of a separable Hilbert space $H$ of dimension
at least two isometrically represents $H$.
\end{corollary}

\begin{proof}
Let $Z$ and $j$ be as in Theorem~\ref{thm:main}. If $K\subset H$
is bounded, choose $R>0$ with $K\subset R B_H$. Then
\[
                       x\longmapsto Rj(x/R)
\]
is an isometric embedding of $K$ into $Z$. A linear isometric
copy of $H$ in $Z$ would contain a two-dimensional Hilbert space.
\end{proof}

For real $H$, the theorem of Godefroy and Kalton also rules out
an isometric embedding of $H$ into $Z$. Thus a single separable
space $Z$ contains isometric copies of all compact subsets of $H$
but no isometric copy of $H$. This answers Question~5.28 and the
first part of Question~5.30 in \cite{mel}, as well as
Problems~1.1 and~1.2 in \cite{zzl}.

\section{A renorming lemma}

In the real case the Lipschitz-free space over $B_H$ contains
a linear isometric copy of $H$ by \cite[Lemma~2.1]{dl}.
We shall renorm this space, keeping the norm of every difference
of two point evaluations. The following lemma reduces the problem
to finding a seminorm which agrees with the original norm on
these differences but on no two-dimensional subspace.

\begin{lemma}\label{lem:renorm}
Let $(F,\|\cdot\|)$ be a separable Banach space and let $p$ be
a seminorm on $F$ with $p\le\|\cdot\|$. There is an equivalent
norm $N$ on $F$ such that
\begin{equation}\label{eq:bounds}
      \max\{p(u),\tfrac14\|u\|\}\le N(u)\le\|u\|
      \qquad(u\in F).
\end{equation}
If $E$ is a two-dimensional subspace of $F$ and $N|_E$ is smooth,
then $p(u)=N(u)=\|u\|$ for every $u\in E$.
\end{lemma}

\begin{proof}
Since $F$ is separable, $B_{F^*}$ is weak$^*$ compact and
metrizable. Choose a weak$^*$ dense sequence $(q_j)_{j\ge1}$
in $B_{F^*}$ and put
\[
                  r(u)=\sum_{j=1}^\infty 2^{-j}|q_j(u)|.
\]
For $0\le t\le1$ let
\[
      N_t(u)=(1-t)p(u)+t(1-t)\|u\|+t^2r(u),
      \qquad N(u)=\max_{0\le t\le1}N_t(u).
\]
The maximum exists by continuity in $t$. Each $N_t$ is a convex
combination of seminorms dominated by $\|\cdot\|$. Taking $t=0$
and $t=1/2$ gives the lower bounds in \eqref{eq:bounds}. Thus
$N$ is an equivalent norm.

Suppose that $N|_E$ is smooth and that the relatively open set
\[
                      U=\{u\in E:p(u)<\|u\|\}
\]
is nonempty. For every $u\in U$ we have
\[
       N_t(u)-p(u)=t\big(\|u\|-p(u)\big)
                        -t^2\big(\|u\|-r(u)\big)>0
\]
for all sufficiently small $t>0$. Hence $N(u)>N_0(u)$ on $U$.

We claim that there are $u\in U$, $v\in E$ and $j\ge1$ with
$q_j(u)=0$ and $q_j(v)\ne0$. Indeed, take $u_0\in U$ and
$v\in E$ linearly independent of $u_0$. By the Hahn--Banach
theorem there is a $q\in B_{F^*}$ with $q(u_0)=0$ and $q(v)\ne0$.
Choosing $q_j$ sufficiently close to $q$ on $\{u_0,v\}$ gives
$q_j(v)\ne0$ and
\[
                    u=u_0-\frac{q_j(u_0)}{q_j(v)}v\in U .
\]
This proves the claim.

Fix $t$ with $N_t(u)=N(u)$. We have $t>0$. Since
$N_t-t^2 2^{-j}|q_j|$ is convex, for real $s$ we obtain
\begin{align*}
 N(u+sv)+N(u-sv)-2N(u)
   &\ge N_t(u+sv)+N_t(u-sv)-2N_t(u)\\
   &\ge 2^{1-j}t^2|s|\,|q_j(v)|.
\end{align*}
The left hand side is $o(|s|)$ as $s\to0$, by differentiability
of $N|_E$ at $u\ne0$. This contradiction proves the lemma.
\end{proof}

\section{Distance functions on a Hilbert ball}

Put $D=B_H$ and let $\Lip_0(D,\K)$ be the space of $\K$-valued
Lipschitz functions on $D$ vanishing at $0$, with the Lipschitz
constant as norm. We use the Lipschitz-free space
\[
  \F(D)=\overline{\operatorname{span}}\{\delta_x:x\in D\}
        \subset\Lip_0(D,\K)^*,\qquad \delta_x(f)=f(x).
\]
We write $\|\cdot\|_{\F}$ for its norm. We extend the action of
$\mu\in\F(D)$ to all Lipschitz functions $f:D\to\K$ by setting
$\mu(f)=\mu(f-f(0))$. Thus $\mu$ vanishes on constants and
\begin{equation}\label{eq:dual}
                 |\mu(f)|\le\|\mu\|_{\F}\Lip(f).
\end{equation}
Testing on $z\mapsto\|z-y\|$ gives
$\|\delta_x-\delta_y\|_{\F}=\|x-y\|$. In particular $\F(D)$ is
separable.

We shall use the fact that if $f_n\to f$ pointwise on $D$ and
$\sup_n\Lip(f_n)<\infty$, then
\begin{equation}\label{eq:pointwise}
           \mu(f_n)\longrightarrow\mu(f)\qquad(\mu\in\F(D)).
\end{equation}
This holds for finite linear combinations of point evaluations.
The general case follows by approximation in $\|\cdot\|_{\F}$
and \eqref{eq:dual} applied to $f_n-f$.

Write $(x,y)=\operatorname{Re}\langle x,y\rangle$ for the real
inner product. For $a,b\in 2D$ and $x\in D$ put
\[
     d_a(x)=\big(4-2(x,a)+\|x\|^2\big)^{1/2},\qquad
     h_{a,b}(x)=\tfrac12\big(d_a(x)-d_b(x)\big).
\]
For $\|a\|=2$ we have $d_a(x)=\|x-a\|$. The formula on $2D$
makes $a\mapsto d_a(x)$ weakly continuous for each fixed $x$.

\begin{lemma}\label{lem:seminorm}
The formula
\begin{equation}\label{eq:p}
              p(\mu)=\max_{a,b\in 2D}|\mu(h_{a,b})|
\end{equation}
defines a seminorm on $\F(D)$ satisfying
\[
 p(\mu)\le\|\mu\|_{\F},\qquad
 p(\delta_x-\delta_y)=\|x-y\|\quad(x,y\in D).
\]
If $|\mu(h_{a,b})|=\|\mu\|_{\F}$ for some $\mu\ne0$, then
$a\ne b$ and $\|a\|=\|b\|=2$.
\end{lemma}

\begin{proof}
Since $1\le d_a(x)\le3$ on $D$, we have
\[
 \nabla d_a(x)=\frac{x-a}{d_a(x)},\qquad
 \|\nabla d_a(x)\|^2
   =1-\frac{4-\|a\|^2}{d_a(x)^2}
   \le 1-\frac{4-\|a\|^2}{9}.
\]
It follows by integration along line segments that
$\Lip(d_a)\le1$, with strict inequality if $\|a\|<2$. Thus
$\Lip(h_{a,b})\le1$, and equality requires $a\ne b$ and
$\|a\|=\|b\|=2$.

For fixed $\mu$, take a maximizing sequence of pairs in
\eqref{eq:p}. By weak sequential compactness of $2D$ we may
pass to a subsequence on which both coordinates converge weakly.
The corresponding functions converge pointwise, so
\eqref{eq:pointwise} gives the maximum. Now \eqref{eq:dual}
yields the upper bound on $p$ and the last assertion of the lemma.

For distinct $x,y\in D$ let $a,b$ be the two points in which the
real affine line through $x,y$ meets the sphere of radius $2$,
ordered so that $a,x,y,b$ occur in this order. Then
\[
       d_a(y)-d_a(x)=d_b(x)-d_b(y)=\|x-y\|.
\]
Hence $h_{a,b}(y)-h_{a,b}(x)=\|x-y\|$, as required.
\end{proof}

We say that a compact set $A\subset D$ \emph{carries} $\mu\in\F(D)$
if $\mu(f)=0$ for every real-valued Lipschitz function $f$ on $D$
which vanishes on a relative neighbourhood of $A$. Here $f$ need
not vanish at $0$. In the complex case one may test real and
imaginary parts separately. For related results on intersections
and support on metric segments in real Lipschitz-free spaces,
see Aliaga, Perneck\'a, Petitjean and Proch\'azka
\cite[Theorem~2.1 and Lemma~3.6]{appp}.

\begin{lemma}\label{lem:intersection}
If $A$ and $B$ carry $\mu$, then so does $A\cap B$. A set
with at most one point carries only the zero vector.
\end{lemma}

\begin{proof}
The assertion for the empty set follows from the definition.
Suppose that $A$ and $B$ are nonempty and that $f$ vanishes
on a neighbourhood of $A\cap B$. Write
$A_r=\{x\in D:\dist(x,A)<r\}$ and define $B_r$ similarly.
There is an $r>0$ such that $f$ vanishes on $A_{2r}\cap B_{2r}$.
Otherwise we could find $x_n$ with $f(x_n)\ne0$ and
$\dist(x_n,A)+\dist(x_n,B)\to0$. By compactness of $A$ some
subsequence would converge to a point of $A\cap B$, a contradiction.

Put $\chi(x)=\max\{0,\min\{1,2-\dist(x,A)/r\}\}$. Then
$(1-\chi)f$ vanishes on $A_r$ and $\chi f$ vanishes on $B_r$.
Both functions are Lipschitz since $D$ is bounded. Applying $\mu$
to their sum gives $\mu(f)=0$.

Finally suppose that $\{z\}$ carries $\mu$. For any real-valued
Lipschitz function $f$ on $D$ put $g=f-f(z)$ and
\[
            g_n=\operatorname{sgn}(g)\max\{|g|-1/n,0\}.
\]
Each $g_n$ vanishes near $z$ and $\Lip(g_n)\le\Lip(f)$.
As $g_n\to g$ pointwise, \eqref{eq:pointwise} gives
$\mu(f)=\mu(g)=\lim_n\mu(g_n)=0$.
\end{proof}

\begin{lemma}\label{lem:line}
Suppose that $\mu\in\F(D)\setminus\{0\}$ and
$|\mu(h_{a,b})|=\|\mu\|_{\F}$. Let $L$ be the real affine line
through $a$ and $b$. Then the compact set $D\cap L$ carries $\mu$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:seminorm}, $a$ and $b$ are distinct points of
the sphere of radius $2$. Put $h=h_{a,b}$. For $x\in D$ write
$u_a=(x-a)/\|x-a\|$ and $u_b=(x-b)/\|x-b\|$. We have
\begin{equation}\label{eq:gap}
 \|\nabla h(x)\|^2
  =\tfrac14\|u_a-u_b\|^2
  =1-\tfrac14\|u_a+u_b\|^2
  \le 1-\tfrac19\dist(x,L)^2.
\end{equation}
Indeed, if $y$ is the orthogonal projection of $x$ onto $L$,
the component of $u_a+u_b$ perpendicular to $L$ is
\[
                (x-y)\left(\frac1{\|x-a\|}+\frac1{\|x-b\|}\right),
\]
and both denominators are at most $3$.

Let $f$ be a real-valued Lipschitz function on $D$ vanishing on
a neighbourhood of $D\cap L$. There is an $\varepsilon\in(0,1)$
such that $f(x)=0$ whenever $x\in D$ and $\dist(x,L)<\varepsilon$.
Otherwise there would be $x_n\in D$ with $f(x_n)\ne0$ and
$\dist(x_n,L)\to0$. The projections of $x_n$ onto $L$ form a
bounded sequence on a line and hence have a convergent subsequence.
The corresponding subsequence of $x_n$ would converge to the same
limit in $D\cap L$, a contradiction.

Set $c=(1-\varepsilon^2/9)^{1/2}$ and choose $\eta>0$ such that
$c+\eta\Lip(f)\le1$. We claim that
\[
                       \Lip(h\pm\eta f)\le1.
\]
On any segment in $D$ the points at distance less than
$\varepsilon$ from $L$ form an interval, possibly empty, on
which $f=0$. On each of the at most two remaining intervals,
\eqref{eq:gap} gives a Lipschitz constant at most $c$ for $h$.
By continuity the estimates hold up to the endpoints. Adding
the estimates on the successive intervals proves the claim.

By \eqref{eq:dual},
\[
       |\mu(h)\pm\eta\mu(f)|\le\|\mu\|_{\F}=|\mu(h)|.
\]
Squaring and adding the two inequalities gives $\mu(f)=0$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

Apply Lemma~\ref{lem:renorm} to $F=\F(D)$ and the seminorm $p$
of Lemma~\ref{lem:seminorm}. Put $Z=(\F(D),N)$ and $j(x)=\delta_x$.
Then $Z$ is separable, $j(0)=0$ and, by \eqref{eq:bounds},
\[
       \|x-y\|=p(\delta_x-\delta_y)
       \le N(\delta_x-\delta_y)
       \le\|\delta_x-\delta_y\|_{\F}=\|x-y\|.
\]

Suppose that $E$ is a two-dimensional subspace of $Z$ on which
$N$ is smooth. By Lemmas~\ref{lem:renorm} and~\ref{lem:seminorm},
for each nonzero $u\in E$ there are $a,b\in 2D$ such that
\begin{equation}\label{eq:attain}
                |u(h_{a,b})|=p(u)=\|u\|_{\F}.
\end{equation}
For each one-dimensional subspace of $E$ choose a nonzero vector
$u$ in it and a pair $a,b$ as in \eqref{eq:attain}. Associate to
this subspace the real affine line $L$ through $a,b$. By
Lemma~\ref{lem:line}, $D\cap L$ carries every vector in the
subspace.

We claim that distinct one-dimensional subspaces give distinct
lines. Otherwise $D\cap L$ would carry two linearly independent
vectors and hence every vector of $E$. Fix the endpoints $a,b$
of the chord cut out by $L$ in $2D$. Since $\dim E=2$, the
linear functional $w\mapsto w(h_{a,b})$ on $E$ has a nonzero
vector $w$ in its kernel. The line $L'$ associated to $\K w$
must differ from $L$, since $L$ determines $a,b$ up to order and
$h_{b,a}=-h_{a,b}$. By Lemma~\ref{lem:intersection},
$D\cap L\cap L'$ carries $w$. This set has at most one point,
contrary to $w\ne0$.

Choose four distinct one-dimensional subspaces of $E$, with
associated lines $L_1,\ldots,L_4$, and put $C_i=D\cap L_i$.
The first two subspaces span $E$, as do the last two. Thus
$C_1\cup C_2$ and $C_3\cup C_4$ each carry every vector in $E$.
By Lemma~\ref{lem:intersection} so does
\[
                   S=(C_1\cup C_2)\cap(C_3\cup C_4).
\]
Since the four lines are distinct, $S$ has at most four points.

Only finitely many real affine lines pass through two distinct
points of $S$. There are infinitely many associated lines, so
we can choose $0\ne u\in E$ for which the line $L$ associated
to $\K u$ meets $S$ in at most one point. Both $S$ and $D\cap L$
carry $u$. Applying Lemma~\ref{lem:intersection} once more gives
$u=0$, a contradiction.\qed

\section*{Acknowledgments}

The original draft was generated exclusively by GPT-Astra 6.3.
The manuscript has so far undergone almost no human revision, and
the arguments have not been subjected to systematic independent
verification.

\end{document}